\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.03in,top=.95in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Polynomial Degree and Broadcast Length in Index Coding},
 pdfauthor={Guy Zyskind},pdfsubject={Index coding and information theory}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf1}
\newcommand{\elllin}{\ell_{\mathrm{lin}}}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\repo}{https://github.com/guyz/papers/tree/main/2026/index-coding}
\numberwithin{equation}{section}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\title{\bfseries\fontsize{17}{21}\selectfont Polynomial Degree and Broadcast Length\\in Index Coding}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1em}\setlength{\rightmargin}{1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
How much can a polynomial encoder shorten an index code? For every
$0<\varepsilon<1/2$ and $0\le\rho<1/2$, we construct undirected graphs on
every sufficiently large number $n$ of vertices with the following property.
Over every finite field and at every block length $b$, an unrestricted
zero-error code uses at most $bn^\varepsilon$ symbols. If each output
has total degree at most $c\log n$ over the field, at least
$bn^{1-\varepsilon}$ symbols are necessary, even with randomized encoding,
arbitrary decoding and average symbol error at most $\rho$. Here
$c>0$ depends only on $\varepsilon$ and $\rho$. This extends Mergen's
separation for vector-linear encoding.

For coded side information, we give a family on $N$ receivers in which a
binary degree-four encoder sends $O(\log^3 N)$ bits per copy, whereas
degree three requires $N^{1/4-o(1)}$. The construction iterates Li's
odd-cycle identity. For Li's original instance on $2^{2k+1}$ receivers we determine the optimal
linear length up to relative error $O(1/k)$. It is
$(2+o(1))b2^k/k$ over every field, uniformly in $b$.

The common argument considers how a broadcast changes as a function of
the receiver. From a table of broadcasts on perturbed inputs we can recover one
independent message per receiver. The degree bounds the dimension of
the space containing each column.
For the matching linear upper bound we partition cyclic words into groups
in which each word has a window distinguishing it from every other member.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
The author selected Yifeng Li's question on linear broadcast length from
a review of recent work, asked for a sharp result and encouraged a search
for stronger consequences. After the model proposed two extensions, the
author asked to treat the three results together and to check their proofs
and relation to prior work.

OpenAI's GPT-6 in Codex developed the arguments, including the placement of
cyclic windows, the iteration of Li's construction and the degree bound for
modular graphs. It drafted the manuscript, searched the literature, wrote
and ran the finite checks, and formalized parts of the proofs in Lean.
Appendix~\ref{sec:checks} describes the formal coverage.
\vfill
{\noindent\small\copyright{} Guy Zyskind.
Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
\quad\href{\repo}{Source, checks and formal proofs}.}
\clearpage
\pagenumbering{arabic}

\section{Introduction}

A sender has $n$ files of $b$ symbols each. Receiver $i$ wants file $i$
and already knows the files at its neighbors in a graph. All receivers
hear the same broadcast. Suppose each transmitted symbol must be a
polynomial of total degree at most $t$ in all the file symbols. How large
must $t$ be for a short broadcast to be possible?

Lubetzky and Stav~\cite{LS} showed that for each fixed $\varepsilon>0$
there are graphs on which binary scalar linear encoding needs at least
$n^{1-\varepsilon}$ bits while an unrestricted code uses at most
$n^\varepsilon$ bits.
Mergen~\cite[Theorem~1]{Mergen} obtained a near-linear rate ratio even
when the linear code can optimize the field and block length. A linear
lower bound alone leaves open what a few layers of multiplications can
accomplish. We allow polynomial encoding over one field and place no
algebraic restriction on decoding.

\begin{theorem}\label{th:graph}
Fix $0<\varepsilon<1/2$ and $0\le\rho<1/2$. There is a constant
$c=c(\varepsilon,\rho)>0$ such that for every sufficiently large $n$
there is an explicit undirected graph on $n$ vertices satisfying both
statements below for every finite field $F$ and every $b\ge1$.
\begin{enumerate}
\item A deterministic zero-error code sends at most $bn^\varepsilon$
symbols of $F$.
\item If each output of the encoder has total degree at most $c\log_2 n$
over $F$, the broadcast has length at least $bn^{1-\varepsilon}$.
This holds with arbitrary decoders and random coins independent of the inputs,
provided the average symbol error on independent uniform files is at most
$\rho$.
\end{enumerate}
\end{theorem}

The average is over receivers, positions in the demanded file, the data
and all coins. For a randomized encoder the degree bound holds after
fixing its coins. In particular, the lower bound holds if each receiver
must recover its entire file with probability at least $1-\rho$ on every
input. The graph depends on the two real parameters but is the same for
every competing field and block length. The unrestricted code uses
different characteristics internally and has the very same input and
output alphabets as its competitor.

For binary files this gives a depth consequence. In a circuit of XOR
gates, constants and two-input AND gates, if every path uses at most $h$
AND gates, induction on gates bounds each output degree by $2^h$. Thus
beating the length bound requires a path with more than $\log_2(c\log_2 n)$ AND gates. The statement concerns the
encoder alone.

\subsection{Two results with coded side information}

A second model permits a receiver to know differences of pairs of symbols
as well as individual symbols. Li~\cite[Theorem~2.4]{Li} gives an example
on $2^{2k+1}$ receivers with a binary quadratic code of length $2k+2$ and
an exponential lower bound for linear codes. We ask how further increases
in the degree affect the achievable length. The following result uses the
same field for the short polynomial code and its competitors.

\begin{theorem}\label{th:hier}
Fix a power of two $D\ge2$. There is an explicit family of binary instances
with coded side information on $N$ receivers, with $N$ tending to infinity,
such that for every $b\ge1$ the following hold.
\begin{enumerate}
\item Degree $D$ suffices for a zero-error broadcast of
$O_D(b(\log N)^{D-1})$ bits.
\item For $1\le t<D$, degree at most $t$ requires
$bN^{1-t/D-o(1)}$ bits, even with arbitrary decoders and average symbol
error bounded by a fixed $0\le\rho<1/2$ on uniform inputs.
\item For each power of two $t\le D$, the minimum zero-error length
at degree at most $t$ is $bN^{1-t/D+o(1)}$.
\end{enumerate}
The error terms in the exponents are uniform in $b$.
\end{theorem}

At $D=4$, a cubic encoder still needs $N^{1/4-o(1)}$ bits per copy,
while a quartic encoder needs only $O(\log^3 N)$. A decoder in the
construction adds a function of the side information to a fixed linear
combination of the broadcast. With this restriction, cubic and quadratic
encoding have the same exponent $1/2$ in the zero-error problem. We
leave the cubic exponent with unrestricted decoding open.

At $D=2$ we can go beyond the exponent. Write $\elllin(F,k,b)$ for
Li's minimum length in field symbols when the encoder is $F$-linear
and may mix all $b$ copies. The decoders are arbitrary. Li gives
\[
 \frac{b2^{k+1}}{2k+1}\le\elllin(F,k,b)\le b2^{k+1}
\]
and asks for the optimum~\cite[Section~6, question~1]{Li}.
\begin{theorem}\label{th:li}
For $d=2k+1$ and $k\ge1$,
\[
 \frac{b2^d}{1+d2^{k-1}}\le\elllin(F,k,b)
 \le \big(1+O(1/k)\big)\frac{b2^d}{1+d2^{k-1}}.
\]
In particular $\elllin(F,k,b)=(2+o(1))b2^k/k$ as $k\to\infty$,
uniformly over all fields, finite or infinite, and all $b\ge1$.
\end{theorem}
The construction works for a single copy. Each receiver contributes
one symbol to exactly one broadcast sum. This determines the leading
constant. It leaves the exact finite optimum and Li's second question on
unrestricted binary codes open.

\subsection{The common argument and prior work}

Fix one independent auxiliary file per receiver. For each receiver $y$
perturb the original data so that its side information stays fixed and
its demand changes by its auxiliary file. Record the broadcast on the
perturbed input as row $y$ of a table. The decoder can read back the
auxiliary files from the table given the base input. On the other hand,
each column belongs to a space of functions of the receiver label. If
the perturbation uses functions in $W$, degree $t$ limits a column to
the span of products of at most $t$ members of $W$. The dimension of that
span bounds how many auxiliary symbols the column can describe.

This argument extends the linear perturbation method in
Li~\cite[Proposition~4.1]{Li}. For ordinary graphs we use the
modular-intersection construction of Lubetzky and Stav~\cite{LS} and
Mergen's binomial complementary fitting matrix in competing
characteristics~\cite[pp.~5--6]{Mergen}. Mergen also reports a
small-average-error extension for linear codes~\cite[p.~5, discussion of
Remark~5]{Mergen}. Here we track the degree in the receiver bits after
polynomial substitution. Using a constant ratio between the set size
and each modulus allows encoder degree proportional to $\log n$.
We use enough components to allow any fixed average error below one half.

Earlier separations for vector-linear coding include the product
construction of Blasiak, Kleinberg and Lubetzky~\cite{BKL}.
Sharififar, Sadeghi and Aboutorab~\cite{SSA} give a finite unicast
instance requiring nonlinear coding at the optimal rate. Riis and
Gadouleau~\cite[Section~5.2]{RG} study degree restrictions on coding
functions in a term model as the field grows. Our lower bound allows a
fixed binary field and unrestricted decoding. For coded side information,
linear minrank characterizations are given in~\cite{LDH,BC}.
Theorem~\ref{th:hier} uses Li's odd-cycle identity recursively. The new
point in the recursion is to make every child inherit the same hidden
shift, even when the child restrictions overlap.

For Theorem~\ref{th:li} the degree-one space has a simple basis indexed
by supports contained in cyclic windows. To achieve its dimension bound,
we build a large family of windows with private representatives, related
to irredundant families of subcubes~\cite{Ellis}. A selection rule from
sequence indexing~\cite{Edgar} lets us extend almost all eligible patterns
in many ways. A matching argument then covers all receivers without a
loss from fractional coding.

\section{A table of broadcasts}\label{sec:table}

Let $F$ be a field. The data form a vector $z\in F^M$ and the
broadcast is $E(z)\in F^\ell$. The receiver set is finite. Receiver $y$
has linear side information $s_y(z)$ and wants $d_y(z)\in F^b$, also
linear. In a graph, $z$ consists of one file per vertex and both maps are
coordinate projections. We measure the total degree of a representation
of each output by a polynomial in the $M$ symbols over $F$. A degree bound
means that such a representation exists. Over finite fields two
representations of a function need not be the same.

Let $Y$ be a nonempty subset of the receivers. For
$h\in(F^b)^Y$ suppose we have shifts $g(y,h)\in F^M$ with
\begin{equation}\label{eq:invisible}
 s_y(g(y,h))=0,\qquad d_y(g(y,h))=h_y .
\end{equation}
For fixed $z,h$ and coins, the table is the function
\[
 T_{z,h}(y)=E\big(z+g(y,h)\big),\qquad y\in Y .
\]
It has $\ell$ columns, one for each transmitted symbol. These evaluations
are a device for the proof. Only one broadcast is sent in the actual code.

Let $W\subset F^Y$ be a subspace containing the constants. Write
$W^{\langle t\rangle}$ for the span of pointwise products of at most $t$
members of $W$, including the empty product. Assume that for each fixed $h$
every coordinate of $y\mapsto g(y,h)$ belongs to $W$. Substitution in
each monomial shows that a degree-$t$ encoder has all table columns in
$W^{\langle t\rangle}$. In particular, if receiver labels are Boolean
vectors of length $m$ and the shifts have degree at most $a$ in the
receiver bits, then
\begin{equation}\label{eq:squarefree}
 P:=\dim W^{\langle t\rangle}\le B(m,at),\qquad
 B(m,u):=\sum_{j=0}^{\min(m,u)}\binom mj ,
\end{equation}
where we take $W$ to be the restrictions of polynomials of degree at
most $a$. Indeed each positive power of a Boolean variable agrees with
that variable. This estimate tracks the supports of the products, which
can give a much smaller bound than multiplying the dimensions.

For an alphabet of size $Q\ge2$ put
\[
 H_Q(e)=\frac{h_2(e)+e\log_2(Q-1)}{\log_2 Q},\qquad
 h_2(e)=-e\log_2 e-(1-e)\log_2(1-e)
\]
with the convention $0\log_2 0=0$.

\begin{lemma}[Table bound]\label{lem:table}
Suppose~\eqref{eq:invisible} holds. Let the columns of the table lie in
a common space of dimension at most $P$, independent of $h$ for every fixed
base input and choice of coins.
\begin{enumerate}
\item If $F$ has size $Q$ and the average symbol error on $Y$ for uniform
data is $e$, then
\begin{equation}\label{eq:table}
                 \ell P\ \ge\ b|Y|\big(1-H_Q(e)\big).
\end{equation}
\item Over any field, if $h\mapsto T_{0,h}$ is linear and decoding is
exact, then $\ell P\ge b|Y|$.
\end{enumerate}
\end{lemma}
\begin{proof}
For exact decoding take $z=0$. Given row $y$ we can decode $h_y$ using
zero side information. Thus the map from $h$ to the table is injective.
Dimension proves the linear assertion, and counting tables proves
the exact assertion over a finite field even without linearity.

For the error bound choose uniform independent random variables
$Z\in F^M$ and $U\in(F^b)^Y$. Let $R$ be all random coins, independent
of $Z,U$. Use the same $R$ on all rows. Conditional on $U=h$, each input
$Z+g(y,h)$ is uniform. Given $Z,R$ and the table $T=T_{Z,U}$, apply the
decoder at $y$ to row $y$ and $s_y(Z)$, then subtract $d_y(Z)$. The resulting
estimate of $U_y$ has exactly that receiver's distribution of symbol errors
under the code. Correlations between different rows do not affect this
argument.

Use entropy in bits. Conditional on $Z,R$, the table takes at most
$Q^{\ell P}$ values. For a symbol estimated with error probability
$p$, the entropy of the true symbol given $Z,R,T$ is at most
$h_2(p)+p\log_2(Q-1)$. To see this, record whether the estimate is wrong
and, if so, which of the other values is correct. Summing over the
coordinates and using concavity gives
\begin{align*}
 b|Y|\log_2 Q
 &= I(U;T\mid Z,R)+H(U\mid Z,R,T)\\
 &\le \ell P\log_2 Q+b|Y|\big(h_2(e)+e\log_2(Q-1)\big).
\end{align*}
This proves~\eqref{eq:table}.
\end{proof}

For fixed $0\le e_0<1/2$ the factor $1-H_Q(e)$ is bounded below by a positive
constant depending only on $e_0$ when $0\le e\le e_0$. Indeed $H_Q$
increases to one at $1-1/Q$, and $H_Q(e_0)\to e_0$ as $Q\to\infty$.

\section{Ordinary graphs and polynomial encoders}\label{sec:graphs}

We first exhibit a single graph component with a short linear code in one
characteristic and a low-degree choice of invisible shifts in every
other characteristic. We then combine components to make the lower bound
independent of the competing field.

\subsection{Two binomial matrices}

For an integer $s\ge1$ take any family $\mathcal V$ of $s$-subsets of
$[2s]=\{1,\ldots,2s\}$. Set $\delta(X,Y)=s-|X\cap Y|$. For a prime power
$h=p^a$, $a\ge1$, put an edge between distinct $X,Y$ if
$h\mid\delta(X,Y)$. Denote this graph by $G_h(\mathcal V)$.
We recall two elementary binomial facts to keep the small-characteristic
case explicit.

\begin{lemma}\label{lem:binom}
If $U$ is a positive power of a prime $l$ and $0\le m<U$, then
$\binom zm\bmod l$ for integer $z\ge0$ depends only on $z\bmod U$.
For fixed $X$ and nonnegative integers $a,c,m$ the function
\[
                 Y\longmapsto\binom{a+c\delta(X,Y)}m
\]
viewed in any field is a multilinear polynomial of degree at most $m$ in
the bits $y_i=\ind[i\in Y]$.
\end{lemma}
\begin{proof}
In characteristic $l$ the identity $(1+T)^U=1+T^U$ gives the first
assertion by comparing coefficients below degree $U$. For the second,
compute the coefficient of $T^m$ in
\[
 (1+T)^a\prod_{i\notin X}\big(1+y_i((1+T)^c-1)\big).
\]
On the specified inputs this is the required coefficient of
$(1+T)^{a+c\delta(X,Y)}$. Each selected $y_i$ contributes at least one
power of $T$. The calculation uses no division in the field.
\end{proof}

\pa{A short code in characteristic p}
The matrix
\[
                 A_{Y,X}=\binom{h-1+\delta(X,Y)}{h-1}\pmod p
\]
has ones on the diagonal and the edges and zeros elsewhere by
Lemma~\ref{lem:binom}. Its column space has dimension at most
$B(2s,h-1)$. Broadcast the values of a basis of the rows on a column of
input symbols over $\F_p$. Each receiver can reconstruct the value of
its row and subtract its neighbors' symbols. This is the usual fitting
matrix argument~\cite{BBJK,LS}. In particular one bit per vertex can be
sent using at most $\lceil\log_2 p\rceil B(2s,h-1)$ bits.

\pa{Invisible shifts in a competing characteristic}
Let $F$ have characteristic $l\ne p$ and put $m=\lfloor s/h\rfloor$.
Use Mergen's change of variable~\cite[p.~5]{Mergen} in the distance
coordinate. Take a positive power $U>m$ of $l$ and choose $c\ge0$ with
$ch\equiv-1\pmod U$. In the prime subfield put
\[
                 C_{Y,X}=\binom{m+c\delta(X,Y)}m\pmod l .
\]
The diagonal is one. At an edge $\delta(X,Y)=ih$ with $1\le i\le m$,
so the top argument reduces modulo $U$ to $m-i$. Hence the entry is zero,
even when $l\le m$. Each column has degree at most $m$ by
Lemma~\ref{lem:binom}.

Take the auxiliary vector $u=(u_X)_{X\in\mathcal V}$, $u_X\in F^b$.
For receiver $Y$ add $C_{Y,X}u_X$ to every file $X$ of this component and
make no change to any other component. The side information stays fixed
and the demand changes by $u_Y$. Equations~\eqref{eq:squarefree}
and~\eqref{eq:table} give the following bound, even when a single
encoder mixes all components and all copies.

\begin{proposition}\label{prop:onegraph}
Suppose a graph contains $G_h(\mathcal V)$ as a component and the
encoding field has size $Q$ and characteristic different from $p$. For
an encoder of degree at most $t$ with average symbol error $e$ in this
component,
\[
              \ell B(2s,mt)\ \ge\ b|\mathcal V|(1-H_Q(e)).
\]
\end{proposition}
The key feature here is $B(2s,mt)$ in place of a bound of order
$B(2s,m)^t$. For fixed $m$ the latter can be superexponential in $s$
when $t$ grows linearly with $s$.

\subsection{Balancing the components}

\begin{proof}[Proof of Theorem~\ref{th:graph}]
Choose a fixed integer $J\ge2$ and $e_0$ so that
$\rho J/(J-1)<e_0<1/2$. Fix $J$ distinct primes. For a given $n$ split the
vertices into $J$ parts whose sizes differ by at most one. Choose the
least $s$ with $\binom{2s}s\ge\lceil n/J\rceil$. For each part take the
first $|\mathcal V|$ subsets in lexicographic order, where $|\mathcal V|$
is the size of that part. The estimates
\[
 \frac{2^{2s}}{2s+1}\le\binom{2s}s\le 2^{2s},
 \qquad \binom{2s}s < 4\binom{2s-2}{s-1}
\]
give $\log_2 n=2s+O_J(\log s)$.

Choose a fixed rational $0<\alpha<1/2$ with
$h_2(\alpha/2)<\varepsilon/2$. For the part of prime $p$ let $h_p$ be
the largest power of $p$ at most $\alpha s$. For large $n$ we have
$\alpha s/p<h_p\le\alpha s$ and $h_p\ge p$. Take the disjoint union of
the corresponding $G_{h_p}(\mathcal V)$.

For the unrestricted code, represent each of the $b$ symbols of a file
in $\lceil\log_2 Q\rceil$ bits. In each part encode each bit position
using its characteristic-$p$ matrix $A$, then pack all the response bits
as base-$Q$ symbols. The total number of field symbols is at most
\begin{equation}\label{eq:conversion}
          1+2b\sum_p\lceil\log_2 p\rceil B(2s,h_p-1).
\end{equation}
Here $\lceil\log_2 Q\rceil\le2\log_2 Q$ and the outer packing incurs at
most one extra symbol. No file outside a receiver's neighborhood is
required for its subtractions.

For $0\le u\le s$ we have $B(2s,u)\le2^{2s h_2(u/(2s))}$. For $u>0$,
sum the binomial probabilities at parameter $u/(2s)$. Each subset of size at most $u$
has probability at least as large as a given subset of size $u$.
The case $u=0$ is immediate. Thus~\eqref{eq:conversion} is at most
$bn^\varepsilon$ for large $n$, uniformly in $b,Q$.

For the converse, at most one part uses the characteristic of $F$.
The other parts together contain at least $n-\lceil n/J\rceil$ receivers.
Some such part has average symbol error at most
$\rho n/(n-\lceil n/J\rceil)\le e_0$ for all sufficiently large $n$.
In this part $m=\lfloor s/h_p\rfloor\le K:=\lceil\max_p p/\alpha\rceil$.
Set $c=\alpha/(3K)$. If $t\le c\log_2 n$, then $mt\le\alpha s$ since
$\log_2 n\le3s$ for large $s$. Proposition~\ref{prop:onegraph} gives
\[
 \frac{\ell}{b}\ \ge\
 \frac{\lfloor n/J\rfloor(1-H_Q(e_0))}
      {2^{2s h_2(\alpha/2)}}\ \ge\ n^{1-\varepsilon}
\]
for all sufficiently large $n$. This uses the uniform positive margin
after Lemma~\ref{lem:table}.
\end{proof}

\begin{corollary}\label{cor:sublog}
For any prescribed integer degree bound $1\le t(n)=o(\log n)$ and
fixed $0\le\rho<1/2$ there is a graph sequence with unrestricted zero-error
rate $n^{o(1)}$ and rate at least $n^{1-o(1)}$ at the prescribed degree
and error tolerance. Rates are measured in broadcast symbols per file
symbol.
\end{corollary}
\begin{proof}
Keep $J$ and $s$ as above and set $\alpha=\sqrt{t(n)/s}$. Then
$\alpha s\to\infty$, $h_p=o(s)$ and $mt=O(\sqrt{s\,t(n)})=o(s)$.
Both binomial sums in the proof are $2^{o(s)}$.
\end{proof}

The matrices depend only on the graph. A direct implementation can
precompute bases and reconstruction coefficients by elimination, using
polynomial time in $n$. Dense matrix multiplication uses at most quadratic
work in $n$ per bit position. There is no reverse communication. The
exponent comparison is asymptotic and may require very large graphs.

\section{A hierarchy over the binary field}\label{sec:tree}

The short code in Section~\ref{sec:graphs} uses several characteristics.
We now give a different family in which both sides of the separation
use binary arithmetic. The receivers have coded side information.
Over the binary field each block with hidden coordinates has just one unknown bit per copy. A quadratic
operation on several hidden coordinates turns that bit into a shift
of a single output precisely when a larger set of positions agrees.
This lets us repeat the operation.

\subsection{Restrictions and hidden coordinates}

Let $a\ge1$, $D=2^a$ and $r\ge1$. Define
\[
 d_0=r,\quad d_j=2d_{j-1}+1=2^j(r+1)-1,\quad
 d=d_a,\quad N=2^d,\quad s=\prod_{j=1}^a d_j.
\]
Label the receivers and data blocks by $x\in\{0,1\}^d$. Build the same
tree of ordered restrictions for each label. The root lists all $d$
positions in order. At a node listing $d_j$ positions, $j>0$, make
$d_j$ children. For child $i\in\mathbb Z/d_j\mathbb Z$, retain the
positions of the parent list at offsets
\[
             i+1,\ i+3,\ \ldots,\ i+2d_{j-1}-1\pmod {d_j},
\]
in that order. These positions are distinct within the child. A leaf
$\lambda$ thus selects an ordered $r$-subset $S_\lambda$ of the original
positions. There are $s$ leaves. Distinct paths correspond to distinct
data coordinates even when they select the same subset.

Block $x$ has a symbol $z_{x,\lambda}\in F^b$ for each leaf. Call this
coordinate hidden at receiver $y$ if $x$ and $y$ agree on $S_\lambda$.
Receiver $y$ knows every coordinate outside its hidden sets. Within each
block it also knows the differences of every pair of hidden coordinates.
It wants the coordinate of its own block on the path taking child zero
at every step. For $a=1$ this is exactly Li's instance with $k=r$.

For a fixed receiver $y$ choose a representative $\widehat z$ consistent with the
observations. In each block with hidden coordinates set one such coordinate
to zero, and fill the others using the known differences. In the receiver's own
block set the demand to zero. Then for some vectors $e_x$,
\begin{equation}\label{eq:represent}
 z_{x,\lambda}=\widehat z_{x,\lambda}
      + e_x\ind[x|_{S_\lambda}=y|_{S_\lambda}].
\end{equation}
Blocks with no hidden coordinate allow $e_x=0$. The demand is $e_y$.
Conversely, arbitrary choices of all $e_x$ preserve the side information.

\subsection{An iterated quadratic encoder}

For the upper bound take $F=\F_2$ and one copy. We recall the binary
form of Li's identity~\cite[Proposition~3.1]{Li}. Write $n=2k+1$ and
take subscripts modulo $n$. For bits $A_i$ put
$v_i=\prod_{h=0}^{k-1}A_{i+1+2h}$. For any bits $W_i$ and $e$,
\begin{equation}\label{eq:cycle}
 \sum_i A_i(W_i+ev_i)(W_{i+1}+ev_{i+1})
 = \sum_i A_i W_iW_{i+1}+e\prod_i A_i.
\end{equation}
Indeed $A_{i-1}v_{i-1}=A_iv_{i+1}$, so the two terms in $eW_i$
cancel. Each $A_i v_i v_{i+1}$ is the full product. There are an odd
number of these products and $e^2=e$.

For a fixed block $x$ introduce formal receiver bits $Y_0,\ldots,Y_{d-1}$.
At a node with restriction $(j_i)_i$ use
$A_i=1+x_{j_i}+Y_{j_i}$. Set each leaf value equal to its message bit.
If the children have values $W_i$, define the node value by
\begin{equation}\label{eq:node}
                   \sum_i A_i W_iW_{i+1}.
\end{equation}
Denote the root by $P_x(Y,z_x)$.

\begin{lemma}\label{lem:iteration}
On evaluation at the receiver label $y$, changing $\widehat z_x$ to $z_x$
in~\eqref{eq:represent} changes the value of any node by $e_x$ times
the indicator of agreement of $x$ and $y$ on that node's restriction.
In particular,
\[
 P_x(y,z_x)+P_x(y,\widehat z_x)=e_x\ind[x=y].
\]
\end{lemma}
\begin{proof}
Equation~\eqref{eq:represent} is the leaf case. At an internal node the
bits $A_i$ indicate agreement on the individual parent positions.
Agreement on child $i$ is $v_i$ in~\eqref{eq:cycle}. By induction the child
values change by $e_xv_i$, with the same $e_x$ for all children. Applying
the identity gives exactly the claimed change for their parent. The
root tests agreement on all positions.
\end{proof}

The sender broadcasts the multilinear coefficients in $Y$ of
$\sum_x P_x(Y,z_x)$, reducing $Y_i^2=Y_i$. At height $j$ the degree in
the data is at most $2^j$ and the degree in $Y$ is at most $2^j-1$.
The two recurrences follow from~\eqref{eq:node}, starting at degrees
one and zero. The sender therefore transmits at most $B(d,D-1)$ bits
of data degree at most $D$. Receiver $y$ evaluates at $y$ and adds
$\sum_x P_x(y,\widehat z_x)$, computed from its side information.
By Lemma~\ref{lem:iteration} the result is $e_y$.

We also need upper bounds at intermediate degrees. Fix $i\le a$, let
$t=2^i$ and select a single node at height $i$. Partition the labels
according to their bits outside its $d_i$ selected positions. Within
each class apply the code on just that subtree. The class and agreement
on the restriction identify a unique member. After recovering a leaf in its own block,
the receiver obtains its demand by adding a known difference.
There are $2^{d-d_i}$ classes. Repeating on $b$ copies gives length at most
\begin{equation}\label{eq:subtree}
                   b\,2^{d-d_i}B(d_i,t-1).
\end{equation}
For $i=0$ this simply broadcasts one sum per class.

\subsection{A converse for lower degrees}

\begin{proposition}\label{prop:tree}
For any degree bound $t$ and any finite field $F$ of size $Q$, every code of
average symbol error $e$ on uniform data satisfies
\begin{equation}\label{eq:treecount}
 \ell\sum_{j=0}^{\min(t,s)}\binom sj2^{rj}
                  \ \ge\ bN(1-H_Q(e)).
\end{equation}
For linear encoders with exact decoding the bound at $t=1$ holds with
right-hand side $bN$ also over infinite fields.
\end{proposition}
\begin{proof}
Use~\eqref{eq:represent} with arbitrary shifts $e_x$ to define
$g(y,e)$. Each coordinate is a function of the receiver bits in one
leaf restriction. A product of at most $t$ such functions depends on the
union of at most $t$ leaf restrictions. For $j$ distinct leaves there are
at most $rj$ bits in the union, so the whole space of functions on the
union has dimension at most $2^{rj}$. Sum these dimensions over choices
of leaves, including the constant for the empty choice. Now apply
Lemma~\ref{lem:table}. For a linear encoder the shifts and the table
depend linearly on the auxiliary data.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hier}]
For fixed $D$ we have $s\le d^a$ and $r=(d+1)/D-1$. At fixed $t$ the
sum in~\eqref{eq:treecount} is at most $(1+s2^r)^t=N^{t/D+o(1)}$.
For $t=2^i$ we have $d_i=(d+1)t/D-1$ and
$B(d_i,t-1)\le(1+d_i)^{t-1}$. Equation~\eqref{eq:subtree} therefore
matches the exponent. At $t=D$ the upper bound is $bB(d,D-1)$ bits.
A single receiver, with its own hidden block freely shiftable, needs
at least $b$ bits for exact recovery. This also follows by varying $e_y$
in~\eqref{eq:represent} and fixing all other shifts.
\end{proof}

For example, at $D=4$ we have $d=4r+3$ and $s=(4r+3)(2r+1)$.
Table~\ref{tab:degree} displays the bounds per copy. This is a
comparison at the same block length and over the same field.
\begin{table}[ht]
\centering
\caption{Zero-error binary length per copy at $D=4$. The lower bounds
allow arbitrary decoders.}\label{tab:degree}
\small
\begin{tabular}{@{}ccc@{}}
\toprule
Degree at most & Lower bound & Upper bound\\
\midrule
1 & $N^{3/4-o(1)}$ & $2^{d-r}$\\
2 & $N^{1/2-o(1)}$ & $(2r+2)\,2^{d-2r-1}$\\
3 & $N^{1/4-o(1)}$ & $(2r+2)\,2^{d-2r-1}$\\
4 & $1$ & $1+d+\binom d2+\binom d3$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Odd degrees with fixed linear use of the broadcast}

The short codes just constructed use decoders of the form
$\lambda_{y,c}(E(z))+f_{y,c}(s_y(z))$, where $\lambda_{y,c}$ is
a fixed linear functional for bit $c$ of receiver $y$. Its coefficients
are independent of the side information.

\begin{proposition}\label{prop:odd}
For binary zero-error codes with these decoders and odd $t\ge3$,
the lower bound~\eqref{eq:treecount} holds with $t-1$ in place of $t$.
In particular at $D=4$ the optimum at degree at most three with these
decoders is $bN^{1/2+o(1)}$.
\end{proposition}
\begin{proof}
Fix $y$ and $c$. Write $P=\lambda_{y,c}\circ E$ in multilinear form.
For $v=g(y,h)$, the side information is unchanged, so
$P(z+v)+P(z)=(h_y)_c$ for every $z$. Write
$\Delta_i P(z)=P(z+e_i)+P(z)$, with $e_i$ a unit vector of the
input space. It follows that $\Delta_iP(v)=\Delta_iP(0)$ for every $i$.

For a squarefree monomial $z^S$,
$\sum_i v_i(\Delta_i z^S)(v)=|S|v^S$. Consequently
$\sum_i v_i\Delta_iP(v)$ is the sum of the odd-degree parts of $P$
at $v$, while $\sum_i v_i\Delta_iP(0)$ is its linear part at $v$.
The odd-degree terms of degree at least three therefore sum to zero
at $v$. In $P(v)+P(0)$ only the linear and positive even-degree terms
are needed.

Discard the constant and all odd parts of degree at least three in each output
of $E$. This operation commutes with the fixed linear functional.
The table of the truncated outputs on $g(y,h)$ still recovers all of $h$
row by row. It has degree at most $t-1$ before substitution. The table
count in Proposition~\ref{prop:tree} now proves the assertion. We use
truncation only on the table of shifts. Decodability of the truncated
encoder on general inputs is unnecessary.
\end{proof}

\pa{Computation}
The restriction tree is public and fixed. A direct sender stores
coefficient arrays indexed by subsets of size at most $D-1$, and
multiplies monomials by taking unions. For fixed $D$ this takes
$O_D(NsB(d,D-1)^2)$ coefficient operations per copy, apart from
indexing. A receiver uses $O_D(Ns)$ operations to form a representative
and evaluate the tree and $O(DB(d,D-1))$ to evaluate the broadcast.
Only differences from a single pivot in each block are needed.
These bounds count a one-way code with substantial side information.

\section{Sharp linear length for cyclic windows}\label{sec:cyclic}

The previous section estimates the dimension by adding contributions
from different restrictions. When $a=1$ the restrictions become cyclic
intervals after a permutation, and the overlaps matter even for the
leading constant. We count the joint dimension and then use almost its
full value as the size of a group served by one sum.

\subsection{The window model and the dimension bound}

Fix integers $q\ge2$ and $1\le k<d$. The labels are the $N=q^d$ words in
$(\mathbb Z/q\mathbb Z)^d$. There is no relation between $q$ and the data
field $F$. Write $I_j$ for the $k$ consecutive positions starting at $j$ modulo
$d$. A block $x$ has $z_{x,j}\in F^b$ for each $j$. Receiver $y$ knows this
coordinate when $x$ and $y$ differ on $I_j$, and knows all pairwise
differences within the remaining coordinates of each block. It wants
one designated coordinate of its own block, which can be obtained from
any other coordinate of that block.

For Li's instance set $q=2$, $d=2k+1$ and put the bits of $x$ in order
$p_t=x_{2t\bmod d}$. The data coordinate indexed by $i=2t-1\bmod d$
in Li's notation tests positions $i+1+2j$ for $0\le j<k$. This is
exactly the window $I_t$ in the new order. Both index changes are
permutations since $d$ is odd.

\begin{theorem}\label{th:cyclic}
Put $D_*=1+d(q-1)q^{k-1}$. For fixed $q$ and $\delta>0$, uniformly in
$d\ge(1+\delta)k$, all fields $F$ and all $b\ge1$, the optimal linear
length $L$ satisfies
\begin{equation}\label{eq:cyclic}
  \frac{bN}{D_*}\ \le\ L\
  \le\ \left(1+O_{q,\delta}(1/k)\right)\frac{bN}{D_*}
       \qquad (k\to\infty).
\end{equation}
The lower bound holds for every $1\le k<d$.
\end{theorem}

\begin{proof}[Proof of the lower bound]
Use $g(y,h)_{x,j}=\ind[x|_{I_j}=y|_{I_j}]h_x$ in
Lemma~\ref{lem:table}. This preserves every directly known coordinate
and shifts both endpoints of every known difference by the same amount.
The table columns lie in the span $W$ of functions of individual windows.

For functions of one letter use the basis consisting of the constant one
and the indicators of the $q-1$ nonzero letters. Taking products gives
a basis of the functions on all labels over every field. Its elements
supported in some window form a basis of $W$. Count the constant once.
For a nonempty support take the first occupied position in a containing
window, reading forward. There are $d$ choices for that position, $q-1$
choices for its factor, and $q$ choices at each of the next $k-1$
positions. Thus $\dim W\le D_*$. When $d\ge2k-1$, the first position
is unique, since two candidates would have both forward distances at
most $k-1$ and the distances sum to $d$. In this case $\dim W=D_*$.
The linear part of Lemma~\ref{lem:table} now gives the bound.
\end{proof}

\subsection{How to share one broadcast sum}

Call $I_{j(x)}$ private for $x$ in a group $G$ if every other member of $G$
differs from $x$ on $I_{j(x)}$. If each member has such a window, send
\[
                          \sum_{x\in G} z_{x,j(x)} .
\]
Each receiver $y$ in $G$ knows every summand other than its own. Indeed,
it is the window assigned to the \emph{other} label $x$ that guarantees
knowledge of that summand. After subtraction, $y$ adds a known difference
within its own block. A common translation of every label by a word in
$(\mathbb Z/q\mathbb Z)^d$ preserves all the required inequalities.

We first build $S$ disjoint sets of labels, called slots. A slot is
specified by a start and a pattern at that start. Every label in the
slot realizes the pattern, and no label in any other slot realizes it
at that start. One can thus select at most one label per slot and serve
the entire selection with a single sum. To handle all labels we will
need many possible choices in each slot.

\subsection{Selecting patterns}

For this construction let
\[
 r=\left\lfloor\frac{\min(k,d-k)}4\right\rfloor,\qquad
 H=\lceil3\log_q k\rceil,\qquad m=\lfloor r/2\rfloor,\qquad u=m-H+1 .
\]
For sufficiently large $k$ we have $2H\le r$, $u\ge2$ and $2H+r\le k+1$.
We need a sparse set of $m$-words meeting every $r$-word. We use the
closed syncmer rule of Edgar~\cite[p.~6]{Edgar}, allowing ties at
either end.

\begin{lemma}\label{lem:boundary}
There is a set $\mathcal B$ of $m$-words such that every $r$-word contains
one of them and
\[
 \beta:=|\mathcal B|/q^m \le 2/u+\binom u2 q^{-H}
                    =O_{q,\delta}(1/k).
\]
\end{lemma}
\begin{proof}
Order the $H$-words. Select an $m$-word when the first or last of its $u$
length-$H$ subwords has minimum rank among all $u$. In an $r$-word choose
a minimum-ranked $H$-subword. It can be extended to an $m$-word with that
subword first or last since $r\ge2m$. This proves the hitting property
for every order.

In a uniform $m$-word any fixed pair of $H$-subwords coincide with
probability $q^{-H}$. For overlapping subwords at distance $j<H$,
equality leaves exactly $j$ free letters in their segment of length
$H+j$. For disjoint subwords this follows by independence.
On words with all subwords distinct, a random order gives probability
$2/u$ of selection. Average over orders and charge every repetition
to the union bound to get the inequality.

An order can also be obtained deterministically. Keep only $m$-words
with $u$ distinct subwords, and consider those with no subword ranked
yet. For each incident $H$-word count its occurrences at an end and its
total occurrences. The ratio of the two totals over $H$-words is $2/u$.
Give the next rank to a word with ratio at most this average, remove
the $m$-words that contain it, and repeat. These removed words have just
had their minimum determined. Rank unused $H$-words arbitrarily.
\end{proof}

Mark a $k$-word $w$ if the following three conditions hold.
\begin{enumerate}
\item Its first and last letters differ.
\item It has no run of $H$ consecutive zeros.
\item For each $0\le h<H$, no prefix has the form $0^h v$ and no suffix
has the form $v0^h$ with $v\in\mathcal B$.
\end{enumerate}
Use one slot for each cyclic start and each marked word. If $R$ is the
number of marked words, a union bound gives
\begin{equation}\label{eq:mark}
 q^k\left(1-\frac1q-kq^{-H}-\frac{2\beta}{1-1/q}\right)
       \le R\le(q-1)q^{k-1}.
\end{equation}
Indeed, for each $h$ the probability of the forbidden prefix is
$q^{-h}\beta$, and likewise for the suffix. The zero padding will
exclude starts just after the copied portions of a word. Summing its
cost over $h$ loses only a constant factor. In particular
$S=dR=(1-O_{q,\delta}(1/k))D_*$.

\subsection{Many completions of every slot}

\begin{lemma}\label{lem:unique}
Every slot admits a set of $M=q^f$ completions, with the same
$f\ge(d-k)/8$ at every slot, each having exactly one marked window.
\end{lemma}
\begin{proof}
Rotate the assigned start to zero. Place its word $w$ in positions
$[0,k)$, numbered from zero. Choose $A\le r$ so that $w_1,\ldots,w_A$
ends in a member of $\mathcal B$. Choose $B\le r$ so that
$w_{k-1-B},\ldots,w_{k-2}$ begins with a member of $\mathcal B$.
Lemma~\ref{lem:boundary} gives both choices. Fix the least possible $A$
and $B$. Extend the label $x$ by copying
\begin{equation}\label{eq:copy}
 x_{k-1+t}=w_t\quad(1\le t\le A),\qquad
 x_{-t}=w_{k-1-t}\quad(1\le t\le B).
\end{equation}

The gap $[k+A,d-B)$ contains the interval $[k+r,d-r)$ of length
$d-k-2r$. In this smaller interval put $H$ zeros, followed by as many
repetitions of $r$ arbitrary letters and $H$ zeros as will fit. Fill every
unused position in the gap by zero. The number of free letters is
\[
 f=r\left\lfloor\frac{d-k-2r-H}{r+H}\right\rfloor.
\]
Writing $g=d-k$, we have $g\ge4r$ and $H\le r/2$. Hence $g-2r-H\ge3g/8$
and the quotient in the floor is at least one. Using
$\lfloor z\rfloor\ge z/2$ for $z\ge1$ gives $f\ge g/8$.

We verify that no other start is marked, whatever the free letters.
For starts $1,\ldots,A$ and $-1,\ldots,-B$, equation~\eqref{eq:copy}
makes the endpoints equal. For $1\le h<H$, the window starting at
$A+h$ ends with a member of $\mathcal B$ followed by $h$ zeros. The
window starting at $-B-h$ begins with $h$ zeros followed by a member
of $\mathcal B$. Both are excluded by the third condition.

It remains to check starts in the inclusive interval
$[A+H,d-B-H]$. A run of $H$ zeros beginning at $z$ in the gap is contained
in every window whose start is in $[z+H-k,z]$. The first available
run starts at $k+A$, the last at $d-B-H$. Consecutive available run
starts differ by at most $r+H$, even across a free block, since each
block is flanked by $H$ zeros. This is at most $k-H+1$. The corresponding
integer intervals therefore leave no uncovered start in the required
range. Such windows fail the second condition. The designated window
remains equal to $w$.
\end{proof}

The slots are disjoint. If a label in another slot agreed on the
specified pattern, it would be marked at that start and hence would
belong to the same slot. In particular any selection of one representative
per slot yields $S$ private windows. This does not by itself give a
partition of the $N$ labels.

\subsection{A matching of labels to translated slots}

\begin{lemma}\label{lem:translate}
Let a finite group of order $N$ contain $S$ disjoint subsets of size $M$,
and let $\eta>0$. If $M(\eta-\ln(1+\eta))>\ln N$, then for
$L_0=\lceil(1+\eta)N/S\rceil$ one can choose $L_0$ translations of
the family and assign every group element to a distinct translated
subset containing it. A subset is indexed by its position in the family
and the index of the translation.
\end{lemma}
\begin{proof}
Join each element $x$ to all pairs (translation index, subset) containing
it after translation. Each right vertex has degree $M$. For a uniform
translation, each $x$ occurs with probability $SM/N$ and occurs in at
most one subset of that translation.

Put $c=1/(1+\eta)$ and let $d_x$ be the number of hits so far. Initially
the potential $\sum_x c^{d_x}$ is $N$. Averaging the next translation
multiplies the potential by $1-(1-c)SM/N$. Choose a translation giving
at most this average. After $L_0$ steps the potential is at most
\[
 N\exp\big(-(1-c)L_0SM/N\big)
      \le N\exp(-\eta M)<c^M .
\]
Every left degree is therefore at least $M$. For any set $X$ of left vertices
there are at least $M|X|$ incident edges. Each neighbor receives at most
$M$ of them, so there are at least $|X|$ neighbors. Hall's theorem gives
the assignment.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:cyclic} and~\ref{th:li}]
Take $\eta=1/k$. For $0\le\eta\le1$,
$\eta-\ln(1+\eta)=\int_0^\eta t/(1+t)\,dt\ge\eta^2/4$.
Since $d-k\ge d\delta/(1+\delta)$, Lemma~\ref{lem:unique} gives
$M\ge q^{(d-k)/8}$, so the condition of Lemma~\ref{lem:translate}
holds uniformly for large $k$. Apply it to the slots. Group assigned
labels by translation index. Undoing the common translation shows each
group has private windows. These groups serve all labels in $L_0$
sums per copy.

Equation~\eqref{eq:mark} gives $D_*/S=1+O_{q,\delta}(1/k)$, and
$D_*/N=O_{q,\delta}(1/k)$ absorbs the ceiling. This proves
\eqref{eq:cyclic}. Taking $q=2$ and $d=2k+1$ gives
Theorem~\ref{th:li} by the permutation at the start of the section.
\end{proof}

\pa{Cost of the schedule}
The order, translations and matching are public and independent of the
data. The deterministic procedures above take polynomial time in $N$,
which is exponential in $d$. With $\eta=1/k$ the potential comparisons can
use integer weights after clearing a common denominator $(k+1)^{L_0}$.
Once the assignment is known, each copy contributes exactly $N$ input
symbols to the sums. A receiver reads one sum, subtracts at most $S-1$
known symbols and adds at most one known difference. No reverse message
is needed. On Li's binary instance the unrestricted quadratic broadcast
of $2k+2$ bits remains much shorter.

\pa{Irredundant subcubes}
For each slot, take the full set of labels agreeing with its window.
These sets form an irredundant family since the selected representatives
are private points. Conversely, their indicator functions are linearly
independent for any such family by evaluation at private points. Thus
the largest irredundant family of subcubes fixing a cyclic $k$-window has
size between $(1-O_{q,\delta}(1/k))D_*$ and $D_*$ in the stated range.
Ellis~\cite{Ellis} studies the unrestricted choice of fixed positions
in the Boolean cube.

\subsection{A sharp error tradeoff for linear encoders}

For a finite field of size $Q$ and $0\le\rho\le1$, let $L_\rho$ be the minimum fixed length
when the encoder is linear for each seed of shared randomness independent
of the files. Require an average block error at most $\rho$ over uniform
data, receivers and randomness. A block error means that at least one
symbol of a receiver's requested file is wrong. Write
$\lambda_j=\max\{0,1-\rho/(1-Q^{-j})\}$.

\begin{proposition}\label{prop:error}
For the parameters of Theorem~\ref{th:cyclic} and the schedule of length
$L_0$ per copy constructed above,
\[
 \frac{\lambda_b bN}{D_*}\le L_\rho\le b\lceil\lambda_b L_0\rceil .
\]
For average symbol error, the bounds are $\lambda_1 bN/D_*$ and
$\lceil\lambda_1 b L_0\rceil$. The block error guarantee and the symbol error guarantee each hold
for every receiver on every input, with probability over shared coins.
\end{proposition}
\begin{proof}
Fix the coins. Let $K_y$ be the image under the demand map of the kernel
of the combined observation $(E,s_y)$, and set $a_y=\dim K_y$. On any
nonempty observation fiber the demand is uniform on a coset of $K_y$.
Thus even an optimal decoder has block error at least
$1-Q^{-a_y}\ge (a_y/b)(1-Q^{-b})$ by concavity. For symbol error at
least $a_y$ coordinate projections of $K_y$ are nonzero, each forcing
error at least $1-1/Q$.

For an encoder of length $\ell$, the table map from the lower bound
has kernel of dimension at least $bN-\ell D_*$. For $h$ in that kernel,
$g(y,h)$ belongs to the kernel of $(E,s_y)$ for each $y$. Consequently
$h_y\in K_y$ and $bN-\ell D_*\le\sum_y a_y$. Averaging the error
inequalities over receivers and coins gives the lower bounds.

Choose uniformly $\lceil\lambda_b L_0\rceil$ groups and send all $b$
sums for each. A receiver in a missing group guesses its block uniformly.
For symbol error choose $\lceil\lambda_1 bL_0\rceil$ sums uniformly
from the $bL_0$ group and copy pairs and guess the missing symbols.
The shared coins specify the indices, so none need to be transmitted.
\end{proof}

\section{Conclusion and Open Questions}

The dimension of the broadcast as a function of the receiver gives
a near-linear separation against polynomial encoding on ordinary graphs.
On cyclic windows the same bound is asymptotically attainable by
linear sums, and composing the underlying quadratic identity separates
successive allowed degrees on a new family.

For the degree-four construction, can a cubic encoder with unrestricted
decoders attain the exponent $1/4$, or can the lower bound be raised
to $1/2$? Proposition~\ref{prop:odd} identifies a restriction on the
decoders that would have to be overcome for an improvement. On ordinary
graphs, can one separate two fixed polynomial degrees over the same
binary field with a polynomial gap, while retaining only uncoded neighbor
information?

For Li's instance, can the leading-order estimate be replaced by an
exact formula at finite $k$ and $b$? In particular, does mixing copies ever
improve the optimal linear rate strictly? A related algorithmic question
is whether a schedule attaining~\eqref{eq:cyclic} can be indexed directly
from a label in time polynomial in $d$ without storing the matching.

\clearpage
\appendix
\section{Scope of the formal verification}\label{sec:checks}

The \href{\repo/checks}{accompanying files} use Lean 4.36.0 and the
Mathlib revision pinned in \code{lakefile.toml}. The statements below
are the formal parts of the arguments. Each name following a namespace
is a declaration in that namespace.

\pa{The table and the degree calculation}
In \code{IndexDegree}, \code{exact\_table} assumes a finite field,
column membership in a fixed subspace and exact recovery of each row's
auxiliary file. It proves the zero-error inequality by counting.
\code{linear\_table} assumes a linear table map over any field and
the same recovery property, and uses injectivity and dimension.
\code{size\_layer} bounds the dimension of a span of squarefree
monomials by its number of allowed supports. \code{substitute}
assumes idempotent input functions and increasing support families
containing the empty set at level zero and closed under union with
addition of levels. It proves the degree bound by induction on expressions
built from constants, variables, sums, products and degree weakening.
\code{column} proves the support bound of Lemma~\ref{lem:binom} for a
binomial of an affine count of zero-one inputs using Pascal's identity.
\code{graph\_bound} combines substitution and exact recovery assuming
each input to the encoder belongs to the degree-$m$ layer. It returns
the cardinality of the family of supports of size at most $mt$ in
place of its binomial sum. These arguments use Mathlib's span induction,
dimension of a span, and finite vector space cardinality theorems.

\pa{Modular filters and composition}
In \code{IndexFilter}, \code{periodic} derives binomial periodicity
from Mathlib's Lucas congruence. \code{favorable} checks the prime-power
divisibility test. \code{competing} assumes $m<l^j$ and
$ch+1\equiv0\pmod{l^j}$ for prime $l$ and gives the values at all
multiples $ih$, $0\le i\le m$. The results are congruences of natural
numbers. In \code{CyclicComposition}, \code{odd\_shift} proves
\eqref{eq:cycle} with periodic agreement bits and a closed list of
child values. \code{iterated\_shift} proves Lemma~\ref{lem:iteration}
for a single block, given its agreement bits and a common shift on
matching leaves. The input is a function on paths.
In \code{IndexOdd}, \code{cancel} takes a multilinear binary polynomial
and a direction in which the first difference is constant. It proves
that the terms of degree at least two, weighted by degree modulo two,
sum to zero on that direction. This is the cancellation in
Proposition~\ref{prop:odd}.

\pa{Windows and matching}
In \code{PrivateWindows}, \code{boundary} puts a minimum-ranked
subword at an end under $H\le m$ and $2m\le r$. \code{unique} uses the
copy equations, the two padded exclusions and the run endpoints and
spacing to rule out every competing start. \code{many\_hits} assumes
a common one-step weight sum $R$ over translations, $0\le c\le1$, and
$N R^{L_0}<N^{L_0}c^M$ for $N$ labels and $N$ translations. It sums over
all sequences of translations to obtain the degree condition.
\code{Broadcast.assign} deduces the assignment from positive $M$, left
degrees at least $M$ and right degrees at most $M$, using Mathlib's bipartite
double counting and finite Hall theorem. \code{Broadcast.private\_window}
uses injectivity and the implication from window agreement to equal slots
within a translation.

The instantiation of these statements with the side information, entropy
and error bounds, asymptotic choices, encoder assembly, application of the
cancellation to decoder functionals, word counts and construction of the padded regions are
written arguments. Finite examples check implementations separately.
\end{document}